\documentclass[a4paper,11pt]{article}
\usepackage[margin=0pt,noheadfoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,courier,microtype,xcolor}
\input{glyphtounicode}
\definecolor{link}{rgb}{.0706,.31374,.3098}
\newcommand{\centred}[2]{\put(297.638,-#1){\makebox(0,0)[b]{#2\strut}}}
\newcommand{\lineat}[2]{\put(297.638,-#1){\makebox[0pt][c]{#2}}}
\usepackage{graphicx}
\makeatletter
\newcommand{\fitbox}[1]{\ifdim\wd0=0pt\box0\else\Gscale@div\ratioX{#1bp}{\wd0}\scalebox{\ratioX}[1]{\box0}\fi}
\makeatother
\newcommand{\atpos}[3]{\put(#1,-#2){#3}}
\newcommand{\anch}[3]{\atpos{#1}{#2}{\pdfdest name{#3} xyz}}
\newcommand{\inside}[5]{\atpos{#1}{#2}{\pdfannot width #3bp height #4bp depth 0bp {/Subtype /Link /Border [0 0 0] /Dest (#5)}}}
\newcommand{\outside}[5]{\atpos{#1}{#2}{\pdfannot width #3bp height #4bp depth 0bp {/Subtype /Link /Border [0 0 0] /A << /S /URI /URI (#5) >>}}}
\newcommand{\face}[3]{%
  \expandafter\font\csname face#1\endcsname=#2 at #3bp\relax
  \expandafter\def\csname #1\endcsname##1##2##3##4{%
    \atpos{##1}{##2}{\csname face#1\endcsname\setbox0=\hbox{##4}\fitbox{##3}}}}
\newcommand{\slot}[1]{\char#1\relax}

\face{SansNote}{cmss10}{9.9626}
\face{SansText}{cmss10}{10.9091}
\face{SquareText}{msam10}{11.3673}
\face{RelationText}{msbm10}{11.3673}
\face{StrongText}{pplb8r}{10.9091}
\face{StrongSubsection}{pplb8r}{11.9552}
\face{StrongSection}{pplb8r}{14.3462}
\face{RomanIndex}{pplr8r}{5.9776}
\face{RomanTiny}{pplr8r}{7.5716}
\face{RomanSmall}{pplr8r}{7.9701}
\face{RomanFoot}{pplr8r}{8.9664}
\face{RomanNote}{pplr8r}{9.9626}
\face{RomanText}{pplr8r}{10.9091}
\face{BracesSmall}{cmr10}{8.3049}
\face{BracesText}{cmr10}{11.3673}
\face{MathletterSmall}{cmmi10}{8.3049}
\face{MathletterText}{cmmi10}{11.3673}
\face{ItalicIndex}{pplri8r}{5.9776}
\face{ItalicSmall}{pplri8r}{7.9701}
\face{ItalicFoot}{pplri8r}{8.9664}
\face{ItalicNote}{pplri8r}{9.9626}
\face{ItalicText}{pplri8r}{10.9091}
\face{GreekIndex}{fplmri}{5.9776}
\face{GreekSmall}{fplmri}{7.9701}
\face{GreekText}{fplmri}{10.9091}
\face{SymbolIndex}{cmsy10}{6.2286}
\face{SymbolTiny}{cmsy10}{7.8896}
\face{SymbolSmall}{cmsy10}{8.3049}
\face{SymbolText}{cmsy10}{11.3673}
\face{ExtText}{cmex10}{10.9091}
\face{OperatorSmall}{fplmr}{7.9701}
\face{OperatorText}{fplmr}{10.9091}
\face{OperatorDisplay}{fplmr}{15.2727}
\face{BlackboardText}{fplmbb}{10.9091}
\face{FigureTiny}{phvr8r}{7.2528}
\face{FigureFoot}{phvr8r}{8.1594}
\face{FigureNote}{phvr8r}{9.066}
\definecolor{ink0}{rgb}{0,0,0}
\definecolor{ink1}{rgb}{0.0706,0.3137,0.3098}
\definecolor{ink2}{rgb}{0.1059,0.2,0.2902}
\definecolor{ink3}{rgb}{0.2784,0.3412,0.3804}
\definecolor{ink4}{rgb}{0.5686,0.2706,0.149}
\def\msvarepsilon{\slot{35}}
\def\msalpha{\slot{97}}
\def\msbeta{\slot{98}}
\def\mschi{\slot{99}}
\def\msdelta{\slot{100}}
\def\msepsilon{\slot{101}}
\def\msgamma{\slot{103}}
\def\mseta{\slot{104}}
\def\mslambda{\slot{108}}
\def\msmu{\slot{109}}
\def\msnu{\slot{110}}
\def\mspi{\slot{112}}
\def\mstheta{\slot{113}}
\def\msrho{\slot{114}}
\def\mssigma{\slot{115}}
\def\mstau{\slot{116}}
\def\msomega{\slot{119}}
\def\msxi{\slot{120}}
\def\mspsi{\slot{121}}
\def\mszeta{\slot{122}}
\def\msDelta{\slot{68}}
\def\msGamma{\slot{71}}
\def\msTheta{\slot{81}}
\def\msOmega{\slot{87}}
\def\msPsi{\slot{89}}
\def\msinfty{\slot{165}}
\def\msprod{\slot{213}}
\def\mssum{\slot{229}}
\def\msminus{\slot{0}}
\def\mscdot{\slot{1}}
\def\mstimes{\slot{2}}
\def\msast{\slot{3}}
\def\mspm{\slot{6}}
\def\msoplus{\slot{8}}
\def\msotimes{\slot{10}}
\def\mssubseteq{\slot{18}}
\def\msleq{\slot{20}}
\def\msgeq{\slot{21}}
\def\mssim{\slot{24}}
\def\msapprox{\slot{25}}
\def\msto{\slot{33}}
\def\msLeftarrow{\slot{40}}
\def\msRightarrow{\slot{41}}
\def\msprime{\slot{48}}
\def\msin{\slot{50}}
\def\msnot{\slot{54}}
\def\msmapstochar{\slot{55}}
\def\msaleph{\slot{64}}
\def\mscalA{\slot{65}}
\def\mscalC{\slot{67}}
\def\mscalD{\slot{68}}
\def\mscalG{\slot{71}}
\def\mscalH{\slot{72}}
\def\mscalI{\slot{73}}
\def\mscalP{\slot{80}}
\def\mscalR{\slot{82}}
\def\mscalS{\slot{83}}
\def\mscup{\slot{91}}
\def\mscap{\slot{92}}
\def\mslfloor{\slot{98}}
\def\msrfloor{\slot{99}}
\def\mslceil{\slot{100}}
\def\msrceil{\slot{101}}
\def\mslbrace{\slot{102}}
\def\msrbrace{\slot{103}}
\def\mslangle{\slot{104}}
\def\msrangle{\slot{105}}
\def\msvert{\slot{106}}
\def\msVert{\slot{107}}
\def\mssetminus{\slot{110}}
\def\msradical{\slot{112}}
\def\msbigl{\slot{0}}
\def\msbigr{\slot{1}}
\def\msvertpiece{\slot{12}}
\def\msVertpiece{\slot{13}}
\def\msBiggl{\slot{16}}
\def\msBiggr{\slot{17}}
\def\msBigl{\slot{18}}
\def\msBigr{\slot{19}}
\def\msBiglbrack{\slot{20}}
\def\msBigrbrack{\slot{21}}
\def\msradicalA{\slot{112}}
\def\msradicalB{\slot{113}}
\def\mssquare{\slot{3}}
\def\mssubsetneq{\slot{40}}
\def\msell{\slot{96}}
\title{How Much Mess Must a Computation Make?}
\author{Mark Stander}
\date{31 December 2026}
\renewenvironment{abstract}{\par\ignorespaces}{\par}
\newcommand{\wordspace}[1]{\spaceskip=#1em\relax}
\begin{document}
\setlength{\unitlength}{1bp}
\pdfoutline goto name{section.1} count 3 {1 Bits of mess}
\pdfoutline goto name{subsection.1.1} count 0 {1.1 Model and conventions}
\pdfoutline goto name{subsection.1.2} count 0 {1.2 Main results}
\pdfoutline goto name{subsection.1.3} count 0 {1.3 Relation to previous work}
\pdfoutline goto name{section.2} count 4 {2 Parity under commuting constraints}
\pdfoutline goto name{subsection.2.1} count 0 {2.1 A binary information inequality}
\pdfoutline goto name{subsection.2.2} count 0 {2.2 A lower bound uniform in the width}
\pdfoutline goto name{subsection.2.3} count 0 {2.3 Trading depth for mess}
\pdfoutline goto name{subsection.2.4} count 0 {2.4 A classical refinement}
\pdfoutline goto name{section.3} count 3 {3 The inclusion order}
\pdfoutline goto name{subsection.3.1} count 0 {3.1 Indexing with a trigger}
\pdfoutline goto name{subsection.3.2} count 0 {3.2 Recovering the three coordinates}
\pdfoutline goto name{subsection.3.3} count 0 {3.3 Decreasing error scales}
\pdfoutline goto name{section.4} count 0 {4 Arbitrary schedules}
\pdfoutline goto name{section.5} count 0 {5 Total size relative to a sample oracle}
\pdfoutline goto name{section.6} count 0 {6 Consequences and open questions}
\pdfoutline goto name{appendix.A} count 13 {A Ordinary preparation and decision classes}
\pdfoutline goto name{subsection.A.1} count 0 {A.1 The prediction and preparation tasks}
\pdfoutline goto name{subsection.A.2} count 0 {A.2 Counting bits of mess}
\pdfoutline goto name{subsection.A.3} count 0 {A.3 The entropy of the actual output}
\pdfoutline goto name{subsection.A.4} count 0 {A.4 Class characterisations at three precision scales}
\pdfoutline goto name{subsection.A.5} count 0 {A.5 From a predictor to a preparation}
\pdfoutline goto name{subsection.A.6} count 0 {A.6 Testing a candidate by inversion}
\pdfoutline goto name{subsection.A.7} count 0 {A.7 Variation in the record weights}
\pdfoutline goto name{subsection.A.8} count 0 {A.8 Operational characterisation by reversal}
\pdfoutline goto name{subsection.A.9} count 0 {A.9 An approximate support projector}
\pdfoutline goto name{subsection.A.10} count 0 {A.10 Sharp thresholds for one ambiguous address}
\pdfoutline goto name{subsection.A.11} count 0 {A.11 Strict inclusions at one bit of advice}
\pdfoutline goto name{subsection.A.12} count 0 {A.12 Polynomially many exceptional addresses}
\pdfoutline goto name{subsection.A.13} count 0 {A.13 One-sided error and longer answers}
\pdfoutline goto name{appendix.B} count 4 {B Preparation conditioned on success}
\pdfoutline goto name{subsection.B.1} count 0 {B.1 A success flag in the record}
\pdfoutline goto name{subsection.B.2} count 0 {B.2 Counting functions and success probabilities}
\pdfoutline goto name{subsection.B.3} count 0 {B.3 Constructing a successful branch with product output}
\pdfoutline goto name{subsection.B.4} count 0 {B.4 Classical heralding and advice}
\pdfoutline goto name{appendix.C} count 5 {C Finite-cost inequalities}
\pdfoutline goto name{subsection.C.1} count 0 {C.1 The feasible region}
\pdfoutline goto name{subsection.C.2} count 0 {C.2 Bounds from one inverse test}
\pdfoutline goto name{subsection.C.3} count 0 {C.3 Repeated trials}
\pdfoutline goto name{subsection.C.4} count 0 {C.4 Amplified trials}
\pdfoutline goto name{subsection.C.5} count 0 {C.5 Consequences of prediction hardness}
\pdfoutline goto name{appendix.D} count 7 {D Mess bounds for a sample oracle}
\pdfoutline goto name{subsection.D.1} count 0 {D.1 The sample oracle and the trade-off}
\pdfoutline goto name{subsection.D.2} count 0 {D.2 A trace moment bound with advice}
\pdfoutline goto name{subsection.D.3} count 0 {D.3 Uniform control of short descriptions}
\pdfoutline goto name{subsection.D.4} count 0 {D.4 Classical records of large support}
\pdfoutline goto name{subsection.D.5} count 0 {D.5 The classical mess bound and constructions}
\pdfoutline goto name{subsection.D.6} count 0 {D.6 The quantum lower bound at small success probability}
\pdfoutline goto name{subsection.D.7} count 0 {D.7 Matching the leading quantum term}
\pdfoutline goto name{appendix.E} count 6 {E Verification, subspaces and weighted addresses}
\pdfoutline goto name{subsection.E.1} count 0 {E.1 An encoding for proof systems}
\pdfoutline goto name{subsection.E.2} count 0 {E.2 Sign tests and promise gaps}
\pdfoutline goto name{subsection.E.3} count 0 {E.3 A converse for dense subspaces}
\pdfoutline goto name{subsection.E.4} count 0 {E.4 An obstruction for a flat source}
\pdfoutline goto name{subsection.E.5} count 0 {E.5 A source matched to the address distribution}
\pdfoutline goto name{subsection.E.6} count 0 {E.6 Reversal with a likelihood check}
\pdfoutline goto name{appendix.F} count 3 {F Oracle consequences and a variant of the shuffle}
\pdfoutline goto name{subsection.F.1} count 0 {F.1 A consequence for decision classes}
\pdfoutline goto name{subsection.F.2} count 0 {F.2 Marks in a public interval}
\pdfoutline goto name{subsection.F.3} count 0 {F.3 A polynomial with a common denominator}
\pdfoutline goto name{section*.21} count 0 {References}

\noindent\begin{picture}(0,0)(0,0)
\lineat{83}{\fontsize{20.74}{25}\selectfont\bfseries How Much Mess Must a Computation Make?}
\lineat{108}{\large\itshape Information retention in classical and quantum reversible circuits}
\lineat{136}{\large Mark Stander}
\lineat{151}{\small\ttfamily\color{link}mark.stander@gmail.com}
\lineat{167}{\small 31 December 2026}
\lineat{192}{\small\bfseries Abstract}
\put(89.638,-209){\begin{minipage}[t]{416bp}
\small\setlength{\parindent}{14pt}\setlength{\parskip}{2pt}\setlength{\baselineskip}{12.6bp}
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
\setlength{\abovedisplayshortskip}{2pt}\setlength{\belowdisplayshortskip}{3pt}
\begin{abstract}\noindent Two reversible circuits can produce exactly the same output distribution. One leaves no trace of the answer in its workspace. The other keeps a perfect copy. We call the mutual information between output and workspace \emph{computational mess}. How much of that mess is unavoidable?

Conditioning $m$ independent fair bits on even parity removes just one bit of entropy. Yet every bounded-arity, constant-depth reversible sampler for this distribution must make $\Omega(m)$ bits of mess. This holds for classical and quantum circuits, with arbitrarily large workspaces and even at fixed trace-distance error $\eta<1/2$. For depth $d$, gate arity at most $g$ and independent clean or maximally mixed inputs, the mess $J$ satisfies
\[
  1+J\ \ge\ c_\eta\,\frac{m}{g^d},\qquad c_\eta>0.
\]
Two layers suffice for exact sampling. Insist on bounded mess and the optimal depth becomes logarithmic. More generally, for the maximally mixed state on the common accepting space of commuting projectors, the maximum number $k$ of output wires touched by any check replaces $g^d$. At zero error the sharp bound is $1+J\ge m/k$.

For uniform strings with Boolean labels, class inclusion is exactly the coordinatewise order on depth, error and mess for depths of order $(\log n)^\alpha$, $0\le\alpha<1$, fixed errors below $1/2$ and zero or polynomially scaled mess budgets.
\end{abstract}
\end{minipage}}
\put(79.37,-438){\begin{minipage}[t]{436.536bp}\normalsize\setlength{\baselineskip}{14.16bp}
\end{minipage}}
\put(79.37,-472){\large\bfseries 1\hspace{1em} Bits of mess}
\put(79.37,-498){\begin{minipage}[t]{436.536bp}\normalsize\setlength{\baselineskip}{14.16bp}\setlength{\parskip}{3pt}
\noindent\textbf{Definition (Bits of mess).} Draw a line between the answer $M$ and everything else the circuit leaves behind, $R$. For the joint output state $\Omega$, the number of \emph{bits of computational mess} across that line is
\[
 J=I(M:R)_\Omega=S(M)+S(R)-S(MR),
\]
with logarithms to base two. One bit of mess means $J=1$. Zero mess means that the joint state factors exactly as a product of its marginals.

A million fair bits in the workspace, independent of the answer, make no mess. Keep a copy of a single fair output bit and you have one bit of mess. Split a Bell pair across the line and you have two. Try getting those numbers by counting wires.

Now try to sample a uniformly random $m$-bit string of even parity. Put independent fair bits $z_i$ on a cycle. In two layers of controlled-NOT gates, write $x_i=z_i\oplus z_{i+1}$ into fresh output bits. Every even string has exactly two preimages, related by flipping every seed. Perfect sample, perfect record. The seeds reveal all $m-1$ bits of information.

Start instead with $m-1$ fair bits and a zero. Run a reversible binary parity tree backwards. Same distribution, zero mess. The price is logarithmic depth.

Can we have the speed of the first circuit and the discretion of the second? Even a quantum circuit with unlimited workspace cannot. Give it a fixed error allowance just shy of $1/2$ and it still makes a linear number of bits of mess at constant depth for bounded gate arity.
\end{minipage}}
\lineat{799.37}{1}

\anch{79.37}{73.701}{Doc-Start}
\anch{78.37}{37.915}{page.1}
\anch{79.37}{446.816}{section.1}
\outside{230.888}{153.53}{133.499}{9.897}{mailto:mark.stander@gmail.com}
\end{picture}

\newpage\noindent

\end{document}